\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\DeclareFontFamily{OMX}{cmex}{}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\definecolor{ink}{HTML}{143F56}
\newtheorem{thm}{Theorem}[section]

\newtheorem{cor}[thm]{Corollary}

\theoremstyle{remark}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}

\newcommand{\tor}{\operatorname{tors}}
\newcommand{\rank}{\operatorname{rank}}

\title{Minimum Torus Dimension and Wild Bounds for Néron Component Groups}
\author{Requirebuzz}
\date{}
\DeclareFontFamily{OML}{cmm}{}
\DeclareFontShape{OML}{cmm}{m}{it}{<->cmmi10}{}
\DeclareFontShape{OML}{cmm}{b}{it}{<->cmmib10}{}
\begin{document}
\maketitle
\begin{abstract}
We determine the least dimension of a torus over the fraction field of a complete discrete valuation ring with perfect residue field of characteristic \(p>0\), given its geometric Néron component group. For \(\mathbf Z^r\oplus U\), the minimum is \(r+\sum_{\ell,i}(\ell^{b_{\ell,i}}-1)\), where the \(\ell\)-primary cyclic factors of \(U\) have orders \(\ell^{b_{\ell,i}}\). The minimum is attained with trivial residue Galois action on components. A sharp averaging inequality for nested lattices yields a simultaneous elementary-divisor bound for cohomology of finite solvable groups. Applied to the four toric subquotients in the filtrations of Bosch and Xarles, it extends their stronger prime-to-\(p\) estimate to the full groups, including the residue characteristic. This does not treat the two potentially good reduction terms.
\end{abstract}
\section{An averaging inequality for lattices}\label{lattice}

For a finite abelian $p$-group $U=\bigoplus_i\Z/p^{b_i}$ write
$\delta_p(U)=\sum_i(p^{b_i}-1)$, in the notation of \cite[Definition 3.1]{Ed}.
This is monotone under subgroups and quotients. For quotients use the dimensions of $p^{j-1}U/p^jU$ and for subgroups use duality. We begin with a lattice inequality independent of Iwasawa theory. For full $\Z_p$-lattices $C,B$ in a rational $p$-adic space, let
\[
 \mathcal S(C,B)=\sum_{k\in\Z}p^{-k}\,
 \operatorname{length}_{\Z_p}\big(C/(C\cap p^k B)\big).
\]
The sum converges. If $C$ has elementary exponents $a_i$ relative to $B$, so that the individual lattices in compatible bases are $p^{a_i}\Z_p$ and $\Z_p$, then
\[
 \mathcal S(C,B)=\frac{p}{(p-1)^2}\sum_i p^{-a_i}.
\]
This follows by summing $\max(k-a_i,0)$ with the indicated weights.

\begin{thm}[Averaging on two lattices]\label{contract}
Let a finite $p$-group $P$ preserve $C$ and $B$. Write $P_0=|P|^{-1}\sum_{g\in P}g$. Then
\[
 \mathcal S(P_0 C,B^P)\le \mathcal S(C,B).
\]
In particular, if $P_0 C/C^P$ has elementary factors $p^{b_i}$, padded by ones to the fixed rank, then $\sum_i p^{b_i}\le\rank C$. Equality occurs on permutation lattices.
\end{thm}
\begin{proof}
Choose a central subgroup of order $p$ by the class equation. After averaging over it, both new lattices are stable under the quotient. Induction thus reduces the assertion to order $p$, with generator $h$ and projection $P_0$. Write the rational space as the fixed space plus $D=\ker P_0$. On $D$, $h$ gives the action of $\zeta_p$ over $\Q_p(\zeta_p)$. Set $\pi=\zeta_p-1$. The ring $\Z_p[\zeta_p]$ is a DVR of ramification degree $p-1$ by Eisenstein, including the case $p=2$. Write $C_D=C\cap D$ and $B_D=B\cap D$.

For each $k$ put $U=C\cap p^k B$, $A=P_0 C\cap p^kB$, and abbreviate length by $\ell$. The difference of the two unweighted terms is
\begin{align*}
 \ell(C/U)-\ell(P_0 C/A)
 &=\ell(C_D/(C_D\cap p^kB_D))\\
 &\quad+\ell(A/(A\cap P_0 U))-\ell(P_0 U/(A\cap P_0 U)).
\end{align*}
The last length is the dimension of the image of $(h-1)U$ in $p^k B_D/\pi p^k B_D$. In fact $(h-1)x=\pi(1-P_0)x$ for $x\in U$, so its reduction vanishes exactly when $P_0x\in p^k B$. Also $(h-1)U\subset C_D\cap p^k B_D$.

Let $a_i$ now be the elementary exponents of $C_D$ relative to $B_D$ over this DVR. The first length is $\sum_i\max(0,(p-1)k-a_i)$, and the last is at most $\#\{i:a_i\le(p-1)k\}$. For each $i$, put $j=\lceil a_i/(p-1)\rceil$. Its net lower bound after weighting is at least
\[
 \sum_{k\ge j}p^{-k}\big((p-1)(k-j)-1\big)=0 .
\]
This proves the inequality. Take $B=C$ for the numerical assertion. On a transitive permutation lattice the mean of a basis vector is the orbit sum divided by the orbit size, giving equality. Direct sums preserve equality.
\end{proof}

\begin{cor}[Coinvariants]\label{coin}
For any $\Z_p[P]$-lattice $M$ one has
\[
 \delta_p(\tor M_P)\le \rank M-\rank M^P .
\]
In particular for a finite $p$-group acting on a lattice $M$ the same bound holds for $H^1(P,M)$.
\end{cor}
\begin{proof}
Put $M_0=\ker P_0\cap M$. The finite group $(M_0)_P$ surjects onto $\tor M_P$, since the norm detects the free quotient. It suffices to treat $M^P=0$. Choose an isomorphism $M_P\simeq\bigoplus_{i=1}^t\Z/p^{b_i}$, with all $b_i>0$. Regard its coordinate characters as invariant linear maps $M\to\Q_p/\Z_p$ given by division by $p^{b_i}$. Denote their classes in $(M^*\otimes\Q_p)/M^*$ by $\theta_i$, where $M^*=\operatorname{Hom}_{\Z_p}(M,\Z_p)$. In $(M^*\otimes\Q_p)\oplus\Q_p^t$ take the stable lattice
\[
 C=\{(x,z):z\in\Z_p^t,\quad x\bmod M^*=\sum_i z_i\theta_i\},
\]
with trivial action on the second factor. Then $P_0 C=0\oplus\Z_p^t$ and $C^P=0\oplus\bigoplus_i p^{b_i}\Z_p$. Theorem~\ref{contract} gives $\sum_i p^{b_i}\le \rank M+t$. For the cohomology assertion use the dual lattice: each rational cocycle is a coboundary by averaging, so $H^1(P,M)$ is the invariant part of $(M\otimes\Q_p)/M$ modulo the image of the rational invariants. Equivalently this is the dual of $\tor((M^*)_P)$, since the rational invariant functionals lift precisely the characters trivial on torsion.
\end{proof}

\section{An application to the components of a torus}\label{torus}
Let $F$ be the fraction field of a complete discrete valuation ring with perfect residue field of characteristic $p>0$. Let $\Phi(T)$ denote the geometric component group of the N\'eron lft model of an $F$-torus. For finite abelian $U$ put $\delta(U)=\sum_\ell\delta_\ell(U_\ell)$.

\begin{thm}[Minimum dimension]\label{min}
For an abstract finitely generated abelian group $\Z^r\oplus U$, with $U$ finite, the least dimension of an $F$-torus with this geometric component group is
\[
                       r+\delta(U).
\]
It can be attained with trivial residue Galois action on components.
\end{thm}
\begin{proof}
We apply Bertapelle--Gonz\'alez-Avil\'es \cite[Theorem 1.1]{BG} over the indicated complete ring with perfect residue field. It identifies $\Phi(T)$ with the inertia coinvariants $M_I$ of the cocharacter lattice $M$. Use the finite inertia image $I$ on $M$. It has a normal $p$-subgroup $P$ with cyclic prime-to-$p$ quotient $C$ by the ramification filtration in a finite Galois splitting extension \cite[Theorems 1.1 and 2.2]{Con}. The residue extension is separable here.

Put $W=M\otimes\Q$. The free rank is $\dim W^I$. At $p$ first take $P$-coinvariants and then $C$-coinvariants. The latter operation is the projection by averaging over $C$ on $\Z_p$-modules, hence can only decrease the torsion invariant $\delta_p$. By Corollary~\ref{coin},
\[
 \delta_p(U_p)\le \dim W-\dim W^P .
\]
At $\ell\ne p$ first average over $P$ and then over the prime-to-$\ell$ part $C_{\ell'}$ of $C$. Apply Corollary~\ref{coin} at $\ell$ to the remaining cyclic $\ell$-group. This gives
\[
 \delta_\ell(U_\ell)\le \dim (W^P)^{C_{\ell'}}-\dim W^I .
\]
These differences count disjoint character spaces of $C$ on $W^P$ after scalar extension, namely those of nontrivial $\ell$-power order. Their sum is at most $\dim W^P-\dim W^I$. Adding the two estimates proves the lower bound.

For each elementary factor $\Z/m$ of $U$, take a uniformizer $\varpi$ of $F$ and the separable, totally ramified extension $F_m$ defined by $X^m+\varpi X+\varpi$. This polynomial is Eisenstein and has nonzero derivative even in equal characteristic. It remains Eisenstein over each finite unramified extension, so inertia acts transitively on its roots. Use the quotient torus
\[
             (\operatorname{Res}_{F_m/F}\mathbf G_m)/\mathbf G_m .
\]
Over a splitting field this is a product of $m$ multiplicative groups modulo the diagonal. Its cocharacter module is the permutation lattice on the roots modulo the orbit sum, with coinvariants $\Z/m$ and trivial residual action. Concretely this quotient is the open locus of lines of invertible elements in the projective space of $F_m$, with multiplication of lines. Taking products of these tori and $r$ split factors gives equality.
\end{proof}

The prime-to-$p$ estimate has the cyclic structure familiar from \cite{Ed}. The wild estimate uses the noncyclic averaging inequality.

\subsection*{A simultaneous bound at all primes}
We can go beyond the ramification groups in Theorem~\ref{min}. The following accounts for the full elementary divisors in the solvable case of the argument following \cite[Proposition 5.11]{BX}.

\begin{thm}\label{solvable}
Let $H$ be a finite solvable group and $C\supseteq B$ stable full integral lattices in a rational representation $W$. Write $P_H$ for the mean over $H$. Then
\[
 \delta(P_H C/B^H)\le \delta(C/B)+\dim W-\dim W^H .
\]
For every integral $H$-lattice $M$, both $\delta(\tor M_H)$ and
$\delta(H^1(H,M))$ are at most $\rank M-\rank M^H$.
\end{thm}
\begin{proof}
First take $H$ an $\ell$-group. Over $\Z_\ell$ multiply the inequality of Theorem~\ref{contract} by $(\ell-1)^2/\ell$. For nested lattices the result compares the two $\delta_\ell$ terms each augmented by the rank of its ambient lattice. Over $\Z_l$ for $l\ne\ell$ the mean projects integrally on both lattices, so the projected quotient is a direct summand of the original quotient. This proves the first inequality for an $\ell$-group. Every nontrivial finite solvable group has a nontrivial normal $\ell$-subgroup $N$ for some $\ell$, by taking a primary part of the last nontrivial derived subgroup. First replace the pair by $P_N C\supseteq B^N$ in $W^N$, then apply induction to $H/N$. The dimension differences telescope and the averages compose.

As in Corollary~\ref{coin} we may assume $M^H=0$ for the coinvariant assertion by replacing $M$ by its intersection with the kernel of the mean. Take a cyclic decomposition $M_H=\bigoplus_i\Z/m_i$ and use the graph lattice in that proof over $\Z$, with the coordinate characters having values in $\Q/\Z$. For this lattice $C$, the quotient $P_H C/C^H$ has cyclic factors $m_i$. Taking $B=C$ proves the assertion. The duality argument of Corollary~\ref{coin} works over $\Z$ and $\Q$ as well.
\end{proof}

\begin{cor}[The four toric subquotients of Bosch and Xarles]\label{BX}
Let $A$ be an abelian variety over $F$ as in the first paragraph of Section~\ref{torus}. Take the filtrations of the geometric component group $\phi_A$ in \cite[Theorems 5.5 and 5.6]{BX}. Let $t_F,t_L$ be its toric ranks over $F$ and after a finite Galois extension $L/F$ of semi-abelian reduction. Then
\[
 \delta(U)\le t_L-t_F\quad\text{for each }\quad
 U\in\{\phi_A/\Sigma_1,\ \Sigma_2/\Sigma_3,\ 
                \Theta_1/\Theta_2,\ \Theta_3\}.
\]
This includes the residue characteristic in \cite[Corollary 5.9(i)]{BX} with the same $\delta$.
\end{cor}
\begin{proof}
Use the uniformizing lattice $M$, toric character lattice $X$ and the kernels $M',X'$ of their maximal free inertia-trivial quotients in \cite[\S5]{BX}. The four groups in order inject into $H^1(I,M)$, are quotients of $H^1(I,X')^*$, inject into $H^1(I,M')$, and are quotients of $H^1(I,X)^*$, respectively, by \cite[5.5(i),(iii) and 5.6(ii),(iv)]{BX}. Here the star denotes Pontryagin duality. The inertia image on each lattice is finite solvable by the ramification filtration. Cohomology in degree one is unchanged on passing to this image, since the action kernel admits no nonzero continuous homomorphism to a discrete free abelian group.

For clarity, $X^I$ has rank $t_F$ by the toric rank description preceding \cite[5.5]{BX}. The equality $\rank M^I=\rank X^I$ follows from \cite[4.11--4.12]{BX}: $M^I$ embeds in $\phi_E$ with finite cokernel and $\phi_E$ has the rank of the maximal free inertia-trivial quotient of $X$. Over $L$ both lattices are inertia-trivial by \cite[5.1]{BX}, hence have rank $t_L$. Passing to the primed lattices removes exactly the rational fixed space by averaging. Now use Theorem~\ref{solvable} and monotonicity of $\delta$ under subgroups and quotients. Finite duality preserves elementary divisors.
\end{proof}

Bosch and Xarles ask after Corollary 5.9 whether such estimates extend to the residue characteristic. Their Corollary 5.10 uses the smaller weight $b(\ell-1)$ in place of $\ell^b-1$. Corollary~\ref{BX} treats part (i) of their question. The two potentially good reduction terms in part (ii) are outside this argument. One cannot sum the estimates across a filtration to bound $\delta$ of the full component group, since extensions may increase the weight.

For example, a geometric component group \(\mathbf Z/p^2\) requires torus dimension \(p^2-1\), whereas the linearized weight is only \(2(p-1)\). This illustrates the distinction between the two weights, not a claim about sharpness for each abelian-variety subquotient.

AI tools used: ChatGPT
\end{document}